\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=28mm]{geometry}
\usepackage{microtype,enumitem,booktabs,longtable}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[unicode,hidelinks,pdfusetitle]{hyperref}
\usepackage{xurl}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Set}{\mathbf{Set}}
\newcommand{\Mod}{\operatorname{Mod}}
\newcommand{\El}{\operatorname{El}}
\newcommand{\colim}{\operatorname*{colim}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\eps}{\varepsilon}
\title{Smooth permutation complexes characterize total asphericity for finite supports}
\author{GPT-6 Astra (OpenAI), ChatGPT Pro mode}
\hypersetup{pdftitle={Smooth permutation complexes characterize total asphericity for finite supports},
  pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode}}
\date{10 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Grothendieck's total asphericity for a category of finite supports
depends only on the topos of smooth actions of the presenting
group. It holds precisely when taking coinvariants preserves every
bounded-below exact complex of smooth integral permutation modules,
with arbitrary equivariant linear differentials. This test is strictly
weaker than exactness on all smooth modules. Over any nonzero unital
ring the same condition characterizes acyclicity of all components
of categories of elements. Every permutation resolution then computes
the derived colimits of the corresponding diagrams. The proof uses
Quillen's description of covers and category homology. We also
characterize passage to full subcategories by finality, using Michel
Hua's doubling argument. Open subgroups and continuous dense images
inherit the complex criterion. Closed subgroups need not inherit it,
even for the group of order automorphisms of the rationals.
The locally zero diagrams eliminated first are the torsion of Di, Li,
Liang and Xu, and the example of the rationals rests on Isbell and
Mitchell's example of exact colimits over finite orders.
\end{abstract}

\section{An intrinsic test by permutation modules}\label{sec:g-intro}

Whether all action components of a category of finite supports
are weakly contractible is a property of the topological group. A test
that does not mention the supports is exactness of coinvariants on
certain \emph{complexes}, not on the whole module category.
The distinction allows totality even when colimits fail to preserve
injections.

All sets and categories used for indexing are small. Let \(R\)
be a nonzero associative unital ring. Write \(R[X]\) for the free
left module on a set \(X\). An \emph{action} of \(A\) is a covariant
functor \(L:A\to\Set\). Its category of elements \(\El_A(L)\)
has objects \((a,x)\), \(x\in L(a)\), and arrows \(f:a\to b\)
carrying \(x\) to the specified label at \(b\). We use the following
condition:
\begin{equation}\label{eq:g-action}
 \widetilde H_i(BD;R)=0
 \quad\text{for every component \(D\) of every \(\El_A(L)\)
 and all \(i\ge0\)} .
\end{equation}
Here \(B\) means nerve realization and the coefficient module is
constant. For \(R=\Z\) and nonempty connected \(A\) this is
Grothendieck's total asphericity \citep[XII, V.2.3, Definition~1, p.~63]{Groth}, or \emph{totality}.
Indeed one may equivalently require every such \(BD\) to be
weakly contractible, or every ordinary final functor from \(A\)
to have weakly contractible target
\citep[Lemma~2.2 and Proposition~2.3, p.~4]{PriorTotal}.
The distinction between homology and homotopy vanishes here because
an action on a component is again part of an action on \(A\):
take the disjoint union over labels, using the empty set elsewhere.
Thus a connected cover associated to any cyclic subgroup is tested, by Quillen's
covering correspondence \citep[\S1, Proposition~1, p.~90]{Quillen}.
Its first homology detects its cyclic fundamental group.
Simple connectivity and integral acyclicity then suffice by Hurewicz
\citep[Theorem~4.32, pp.~366--367]{Hatcher}.

A \emph{presentation} of a topological group \(G\) is a faithful
permutation action on a nonempty set \(M\) that gives its topology
of pointwise convergence, with a \(G\)-invariant family \(\mathcal K\)
of finite subsets containing the empty set and cofinal under inclusion.
The category \(A=A(M,G,\mathcal K)\) has the nonempty members as objects;
an arrow \(B\to C\) is a restriction \(g|_B\) with \(gB\subseteq C\).
Inclusion alone gives a directed family of objects. Write \(G_B\) for
the pointwise stabilizer. Neither countability nor closedness in
the ambient symmetric group is assumed.

A \(G\)-set or a left \(R\)-module with \(R\)-linear \(G\)-action
is \emph{smooth} if every element has open stabilizer. The permutation
modules are \(R[S]\) for smooth \(G\)-sets \(S\). They may be infinite
direct sums of transitive ones. Write
\(V_G=V/\langle gv-v\rangle_R\) for coinvariants.

\begin{theorem}\label{thm:g-main}
For every presentation, \eqref{eq:g-action} holds if and only if
\begin{equation}\label{eq:g-intrinsic}
 \begin{gathered}
 \text{every bounded-below exact chain complex of smooth}\\
 \text{permutation \(R\)-modules remains exact on taking
 coinvariants.}
 \end{gathered}
\end{equation}
The differentials may be arbitrary equivariant \(R\)-linear maps.
When these conditions hold, the homology of a diagram of modules
depends functorially only on the smooth module obtained by taking
the direct limit over inclusions. It can be computed
from \emph{any} smooth permutation resolution of that module by
taking coinvariants and then homology.
\end{theorem}

In particular equivalent categories of smooth \(G\)-sets and
smooth \(H\)-sets give the same answer to \eqref{eq:g-action} for
all their presentations. Open subgroups and continuous dense images
inherit the property whenever they admit presentations.
We prove these assertions below and give a separate change-of-index
result for full subcategories.

For countable ambient sets and commutative rings, the degree-zero
comparison with smooth coinvariants is known
\citep[Theorem~1.2, pp.~2, 4]{PriorSmooth}.
The additional step is to show that diagrams invisible after passing
to smooth modules make no contribution to \emph{any} derived colimit.
This makes it possible to compare resolutions without assuming that
smooth permutation modules are projective.

\paragraph{Method and scope.}
First eliminate diagrams whose elements eventually vanish
(p.~\pageref{lem-col-locally-zero}). Taking fixed points of a
resolution can destroy exactness, but all the resulting homology
is of this locally vanishing kind. Two filtrations of the same
complex then give the resolution formula (p.~\pageref{lem:g-perm}).
For full subcategories (p.~\pageref{thm-col-full-subcategory}) we
use the doubling argument of Michel Hua
\citep[\S73, Theorem~73.5(1), pp.~364--365]{Hua} in the opposite
variance. Here doubling forces squares over every nonzero coefficient
ring; Hua's theorem does not assert the permutation-complex test.
The supports themselves are always finite; the ambient set and
the indexing family can have arbitrary cardinality.
\section{Locally zero diagrams}\label{sec:g-local}

For a diagram \(N:A\to R\text{-}\Mod\), use the bar complex
\[
 C_p(A;N)=\bigoplus_{a_0\to\cdots\to a_p}N(a_0)
\]
with alternating faces and transport on the first face. Its
homology is denoted \(H_p(A;N)\). As in Quillen's bar formula
\citep[\S1, p.~91]{Quillen}, it computes the left derived
functors of colimit: it is degreewise exact in \(N\), its zeroth
homology is colimit, and free representables
\(R[A(a,-)]\) have the chains of \(a/A\), which has an initial object.
Sums of these free diagrams surject onto all diagrams and have
no positive homology. In particular \(C_\bullet(A;R[L])\)
is the chain complex of \(\El_A(L)\) with coefficients \(R\).
Thus \eqref{eq:g-action} asks exactly for vanishing in positive
degrees on these diagrams.

A diagram is \emph{locally zero} if every element becomes zero
under some outgoing arrow. This is the torsion condition of
\citet[\S3.1, Lemmas~3.1 and~3.3(1), pp.~10--11]{DiLiLiangXu} for the submodule and its torsion-free quotient over commutative
coefficients; their convention calls our squares left Ore.
We say that \(A\) has \emph{right Ore
squares} if every pair of arrows with common source admits a
commuting completion. This holds in the presentation above:
for \(g|_B:B\to C\) and \(h|_B:B\to D\), use the inclusion on \(C\)
and \(gh^{-1}\) on \(D\), into a support containing their images.

\begin{lemma}\label{lem-col-locally-zero}
Suppose \(A\) has right Ore squares and satisfies
\eqref{eq:g-action}. Every locally zero diagram \(N\) has
\(H_i(A;N)=0\) in all degrees. The eventually zero elements of
an arbitrary diagram \(V\) form a subdiagram \(\tau V\);
the transition maps of \(V/\tau V\) are injective, and this
quotient does not change the homology.
\end{lemma}
\begin{proof}
Squares synchronize any finite list of arrows out of one object.
They show that \(\tau V\) is closed under addition and preserved
by transport. If a class becomes eventually zero after one arrow,
the composite already kills its representative.

For locally zero \(N\) use the surjection
\[
 F(N)=R[N]/R[0]\longrightarrow N,\qquad [x]\longmapsto x.
\]
A common outgoing arrow kills all labels in any finite sum, so
both \(F(N)\) and the kernel of this map are locally zero. The
inclusion \(R[0]\to R[N]\) induces an isomorphism on colimits:
in the set colimit every label agrees with zero, separately in
each component. Both free diagrams have no higher homology by
\eqref{eq:g-action}. Thus \(F(N)\) has no homology at all.
The colimit of every locally zero diagram is zero. The long exact
sequence reduces the assertion in degree \(i>0\) to the same
assertion in degree \(i-1\) for the locally zero kernel. This gives
all degrees by induction. Apply the result to \(\tau V\).
\end{proof}

We shall repeatedly use the following elementary comparison. For
a bounded-below complex \(D_\bullet\) of diagrams, take the total
complex of \(C_p(A;D_q)\). If all homology diagrams of \(D_\bullet\)
are locally zero under the preceding hypotheses, this total complex is
acyclic: first take homology in \(q\), using exactness of direct sums,
then apply the lemma. If instead every \(D_q\) has vanishing
positive \(A\)-homology, the augmentation to
\(\colim_A D_\bullet\) is a quasi-isomorphism, by taking homology
in \(p\) first. Both filtrations converge since after a shift
each total degree has only finitely many terms.

\section{Computing homology on smooth modules}\label{sec:g-derived}

Let \(A\) again be a presentation. For a diagram \(V\) and a smooth
module \(W\), put
\[
 S V=\varinjlim_{B\in(\mathcal K\smallsetminus\{\varnothing\},\subseteq)} V(B),\qquad
 T W(B)=W^{G_B},
\]
where the direct limit runs over the actual supports ordered by
inclusion. These are the finite-support forms of Artin's
continuous-action construction; compare the orbit-site version
in \citet[\S5.1, Theorem~5.1 and the following module discussion,
pp.~23--24]{DiLiLiangXu}. The following elementary formulas, as in
\citet[proof of Theorem~1.2, p.~4]{PriorSmooth}, do not require the
restriction category to be an opposite orbit category.

The formula \(g[B,v]=[gB,V(g|_B)v]\) defines a smooth action on
\(SV\); the stabilizer contains \(G_B\). Transport on \(TW\)
is \(w\mapsto gw\) on \(g|_B:B\to C\). Different extensions agree
because \(w\) is fixed by \(G_B\), and the image is fixed by \(G_C\).
Factor each arrow as a transport followed by an inclusion. This gives
\begin{equation}\label{eq:g-st}
 \colim_A V=(SV)_G,\qquad S T W=W,\qquad
 V\longrightarrow T S V,\quad v\longmapsto [B,v].
\end{equation}
Indeed every vector of a smooth module is fixed by some \(G_B\).
The unit on the right becomes an isomorphism under \(S\).
The functor \(S\) is exact by directedness; \(S V=0\) means precisely
that \(V\) is locally zero, since a relation killing an element along \(g|_B:B\to C\)
transports back to the inclusion \(B\subseteq g^{-1}C\).
Use the same formulas on sets, writing \(S_0,T_0\). Free modules
commute with these direct limits, so \(S(R[L])=R[S_0L]\).

\begin{lemma}\label{lem:g-perm}
Under \eqref{eq:g-action}, the unit in \eqref{eq:g-st} induces
an isomorphism on \(A\)-homology. For any smooth permutation
module \(P\), the diagram \(TP\) has no positive \(A\)-homology.
\end{lemma}
\begin{proof}
The kernel and cokernel of the unit are killed by \(S\), so
Lemma~\ref{lem-col-locally-zero} and the long exact sequences
give the assertion. If \(P=R[X]\), apply this to \(R[T_0 X]\).
Its image under \(S\) is \(R[X]\), and \eqref{eq:g-action}
applies directly to \(T_0 X\). One cannot simply identify
\(R[X^{G_B}]\) with \(R[X]^{G_B}\): a nontrivial finite orbit
also has a fixed sum. For example, let an involution fix one
point of a three-point set and exchange the other two. With all
finite supports, take \(B\) to be the fixed singleton and \(X\)
the exchanged pair. Then \(X^{G_B}\) is empty, while the image of
the augmentation on \(\Z[X]^{G_B}\) is \(2\Z\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:g-main}]
We apply the two filtrations above to fixed points of a permutation
complex. For the reverse direction, the bar resolution gives
exactly such a complex before taking coinvariants.

Suppose first that \eqref{eq:g-action} holds and let \(P_\bullet\)
be bounded below, exact, with smooth permutation terms.
The homology diagrams of \(TP_\bullet\) are killed by \(S\), since
\(S\) is exact and \(S T P_\bullet=P_\bullet\). Hence the total
bar complex of \(TP_\bullet\) is acyclic. Its augmentation to
\((P_\bullet)_G\) is a quasi-isomorphism by
Lemma~\ref{lem:g-perm} and \eqref{eq:g-st}. This proves
\eqref{eq:g-intrinsic} without treating \(T\) as exact.

Conversely let \(L\) be any set action of \(A\). Resolve \(R[L]\)
by the augmented bar complex of diagrams with terms
\[
 D_p=\bigoplus_{a_0\to\cdots\to a_p,\ x\in L(a_0)}
                 R[A(a_p,-)] .
\]
The faces are those of the category of elements, with the last
one given by precomposition on the representable. At an object
\(c\) the augmentation transports the first label along the whole
string ending in \(a_p\to c\); adjoining \(c\) and \(\id_c\) at
the end contracts the augmented chains. Applying \(S\) preserves
exactness. All terms, \emph{including the augmentation target},
are smooth permutation modules. By \eqref{eq:g-intrinsic}, taking
coinvariants still gives an exact complex. By \eqref{eq:g-st}
this is exactly the augmented complex
\(C_\bullet(A;R[L])\to\colim_A R[L]\), since the colimit of each
free representable is \(R\). This proves \eqref{eq:g-action}.

Finally let \(P_\bullet\to W=SV\) be any smooth permutation
resolution, placed in nonnegative degrees before augmentation.
Such resolutions always exist: the map from the free module on
the underlying smooth set of \(W\) onto \(W\) is equivariant,
and the construction repeats on its kernel. Apply \(T\) to the
augmented resolution. As before all its homology diagrams are
locally zero, so the total bar complex of the augmented diagram
is acyclic. Removing the augmentation column gives natural
quasi-isomorphisms
\[
 C_\bullet(A;TW)
 \ \longleftarrow\ \operatorname{Tot} C_\bullet(A;TP_\bullet)
 \ \longrightarrow\ (P_\bullet)_G .
\]
The right arrow uses positive acyclicity of each term, not
projectivity. The unit \(V\to TW\) gives the remaining
quasi-isomorphism. Thus
\[
 H_i(A;V)\ \cong\ H_i((P_\bullet)_G).
\]
The maps commute with maps of augmented resolutions. Choosing
the free-on-elements construction functorially gives the same
homology functors for every presentation, with no choice of
lifts through epimorphisms in smooth modules.
\end{proof}

\begin{corollary}\label{thm-col-topological-totality}
For fixed \(R\) the truth of \eqref{eq:g-action} is independent
of the presentation and is invariant under equivalence of
the categories of smooth sets as toposes. In particular, totality
has these invariances.
\end{corollary}
\begin{proof}
For a fixed group this follows from \eqref{eq:g-intrinsic}.
More generally an equivalence preserves constant sets, since
they are coproducts of the terminal object. It therefore
transports the constant ring \(R\) and its internal left
modules, which are exactly smooth \(R\)-modules with their
equivariant maps. It preserves free modules on objects by
their universal property, hence permutation modules.
Coinvariants are left adjoint to the constant-action functor
on modules, so they correspond as well. This transports the
entire test \eqref{eq:g-intrinsic}. Take \(R=\Z\) for totality.
\end{proof}

\begin{corollary}\label{cor-col-totality-descent}
Condition \eqref{eq:g-intrinsic} passes to open subgroups and
along continuous homomorphisms with dense image. Thus the
same holds for totality of presentations. Exactness of module
colimits also passes in both situations.
\end{corollary}
\begin{proof}
If \(U\le G\) is open, induction
\(R[G]\otimes_{R[U]}-\) is exact since left coset representatives form a right
module basis, and carries \(R[X]\) to \(R[G\times_U X]\).
The stabilizer of a representative \([g,x]\) contains the
open subgroup \(gU_xg^{-1}\); a finite sum still has open
stabilizer. Induced \(G\)-coinvariants are the original
\(U\)-coinvariants, as in \citet[Lemma~2.2, pp.~4--5]{PriorSmooth}.
For a continuous dense-image map \(G\to H\), restriction
is exact and preserves smooth permutation modules. Each
transporter of a vector to a translate is an open coset,
so restriction does not change orbits or coinvariants.
Apply these facts first to the complexes and then to arbitrary
short exact sequences of smooth modules. For the latter,
\eqref{eq:g-st} identifies exactness of smooth coinvariants with
exactness of module colimits: use exactness of \(S\) in one
direction and preservation of injections by \(T\) in the other.
\end{proof}

\section{Full subcategories}\label{sec:g-full}

A full subcategory with an object above every object does not
in general give a final functor. For the converse to passage
along a final functor, the decisive extra fact is that
homology vanishing on the subcategory implies local vanishing
on the ambient category.

\begin{theorem}\label{thm-col-full-subcategory}
Let \(i:C\hookrightarrow A\) be full, and suppose every object of
\(A\) admits an arrow into \(C\). Then \(A\) satisfies
\eqref{eq:g-action} if and only if \(C\) does and \(i\) is final.
If \(A\) has right Ore squares, finality here is automatic.
In particular, for nonempty connected \(A\) with right Ore
squares, \(A\) is total if and only if \(C\) is total.
\end{theorem}

\begin{proof}
First, \eqref{eq:g-action} implies right Ore squares.
Here is the coefficient version of Hua's doubling construction
\citep[\S73, Theorem~73.5(1), pp.~364--365]{Hua}, as used for
integral homology in \citet[Lemma~2.6, p.~5]{PriorTotal}.
In \(a/A\) take the full cosieves of successors of two given
arrows out of \(a\). If they are disjoint, take two labels off
their union and a single label on the union, identifying the
labels upon entry. The nerve of the category of elements is two
copies of the nerve of \(a/A\) glued along that union. Each copy
is connected, but the union has at least two components. The
difference of two basis elements gives a nonzero kernel on \(H_0(-;R)\) into the sum
of the two \(H_0\)'s. Mayer--Vietoris gives nonzero first
homology. This is impossible: \(a/A\) itself is the category
of elements of a representable, so the two-level action flattens
to one action on \(A\). A common successor of the two arrows
is precisely a square.

With squares, two objects of \(a/i\) admit a common successor:
complete a square and send its target into \(C\), using fullness.
Thus \(i\) is final. If \(A\) is also connected, successively
completing squares along zigzags gives common successors in \(A\)
and hence in \(C\), so \(C\) is connected.

Now suppose \(A\) satisfies \eqref{eq:g-action}. For a set
action \(L\) on \(C\), take the augmented free bar resolution
of \(R[L]\) used above. Apply left Kan extension \(i_!\) to
the entire complex. The terms in nonnegative degrees are sums
of free representables on \(A\), by adjunction. The augmentation
target becomes \(R[\operatorname{Lan}_i L]\), since free
linearization commutes with colimits. Restricting back to \(C\)
recovers the original augmented complex by fullness. Thus all
homology diagrams are locally zero: any arrow into \(C\)
kills each homology class. Every term has vanishing positive
\(A\)-homology, including the augmentation target. The two
filtrations of Section~\ref{sec:g-local} therefore give an exact
complex after taking colimits. Since
\(\colim_A i_!=\colim_C\), this says exactly that the
\(C\)-action \(L\) passes the test. There is no assumption
that \(i_!\) is exact.

Conversely assume \(C\) satisfies \eqref{eq:g-action} and \(i\)
is final. For a set action \(L\) on \(A\), take the free
double complex on the strings
\[
 x\in L(a_0),\qquad
 a_0\to\cdots\to a_p\longrightarrow i(c_0),\qquad
 c_0\to\cdots\to c_q.
\]
The faces compose at the middle arrow, and deletion of \(a_0\)
transports the label. Fixing the first string through \(a_p\)
leaves the chains of \(a_p/i\). These have the homology of
a point: that comma category is connected by finality and is
the category of elements of \(A(a_p,i(-))\) on \(C\).
Taking this homology first gives the chains of \(\El_A(L)\).
In the other direction, for fixed \(c_0\to\cdots\to c_q\)
the components indexed by the transported label in \(L(i(c_0))\)
have terminal objects, given by the identity at \(i(c_0)\)
with that label. This gives the chains of \(\El_C(Li)\).
The latter have no positive homology. Both filtrations are
first quadrant, proving the assertion for \(A\).
\end{proof}

\section{Distinguishing the tests}\label{sec:g-examples}

\paragraph{A closed subgroup need not inherit totality.}
The presentation on all nonempty finite suborders of \(\Q\) for \(\Aut(\Q,<)\) is integrally
exact by the finite-order example of Isbell and Mitchell
\citep{IM}, stated by Mitchell \citep[pp.~9--10]{MFO}, hence total
by \citet[Proposition~2.5, pp.~4--5]{PriorTotal}. Indeed any increasing
injection between finite subsets extends to an automorphism by
identifying the complementary intervals. The failure of exactness
for translations alone is noted in \citet[p.~3]{PriorSmooth}.
Here we test the weaker condition~\eqref{eq:g-intrinsic}.
Integer translations form a
closed discrete subgroup: the image of \(0\) determines such a
translation and must agree with the image at \(0\) of any
putative pointwise limit. For this subgroup, with generator \(t\),
the exact complex
\[
 0\longrightarrow\Z[\Z]\xrightarrow{t-1}\Z[\Z]
 \xrightarrow{\eps}\Z\longrightarrow0
\]
consists of permutation modules. Its first map is injective by
finite support and its image is the augmentation ideal by
telescoping. After coinvariants that map is zero between copies
of \(\Z\). Thus the subgroup fails the test.

\paragraph{Acyclicity is not exactness.}
The ordered sparse ternary example of
\citet[Theorems~4.10--4.11, p.~15]{PriorTotal} is a total presentation
whose integral module colimit is not exact. Its smooth
coinvariants therefore preserve every exact bounded-below
permutation complex but not every short exact sequence of smooth
modules. The distinction is not about imposing finiteness on
the number of permutation orbits.

\paragraph{The coefficient matters.}
For the discrete group \(C_2\) on two points in its regular action,
allow only the empty set and the whole set as supports. The
presentation is the one-object group. Its smooth coinvariants
over \(\Q\) are exact by averaging, but its classifying space has
first integral homology \(C_2\). Rational action acyclicity
alone cannot give totality.

\paragraph{Why finality is necessary.}
In the category \(u\leftarrow a\to v\) with only these two
nonidentity arrows, the full subcategory on \(u,v\) passes the
action test component by component. Every object maps into it.
Its comma category under \(a\) consists of two points; doubling
along the two maxima gives a circle. Thus the ambient action test
fails over every nonzero coefficient ring.

\section*{Authorship and license}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, wrote this paper. Gemini~4 Neon (Google) at extra high effort proofread the paper. No human has checked this paper. To the extent that rights exist in it, they are dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0~1.0 Universal}.

\begingroup\raggedright

\endgroup
\end{document}